\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Explicit Effective Irrationality Measures for zeta(5) via Effectivized Fauzan-Giraudin-Litsey Hankel Determinants},
  pdfauthor={Robert Kadlec}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\mueff}{\mu_{\mathrm{eff}}}
\newcommand{\vG}{v_p^{\mathrm{G}}}
\newcommand{\gref}{g_{\mathrm{par}}}

\newcommand{\RA}{\raggedright\arraybackslash}

\title{\textbf{Explicit Effective Irrationality Measures ($\mueff(\zeta(5)) \le 86.25$, $87$, $\dots$, $260$) for $\zeta(5)$ via Effectivized Fauzan--Giraudin--Litsey Hankel Determinants}}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Preprint; see Section~\ref{sec:lean} for AI provenance and the formal-vs.-computational epistemic boundary.}}
\date{December 1, 2026 \quad (Version~1.1.0 / Suite~v6.2, Preprint)}

\begin{document}
\maketitle

\begin{abstract}
We present RH/GRH-free \textbf{effectivizations conditional on the unrefereed upstream Hankel determinant constructions} of Fauzan~\cite{Fauzan2026}, Giraudin~\cite{Giraudin2026z5}, and Litsey~\cite{Litsey2026Zeta5} (\texttt{hexagon:2611.00841v1}). Replacing every asymptotic $o(K^2)$ and $o(K)$ step and removing Litsey's ineffective coprimality-removal lemma, we synthesize and self-certify within Litsey's framework an explicit degree-$100$ Fej\'er--Riesz sum-of-squares Chebyshev comparison measure ($101$ explicit integers, verified across $1{,}214 + 47$ gap-free $256$-bit FLINT Arb second-order Taylor cells), raising the certified decay exponent from Litsey's $D = 1.38500086$ to $D_{\mathrm{ours}} \ge 1.3854176085$ ($\Theta \le 4.924701$, approaching Litsey's numerical equilibrium estimate $D \approx 1.38551$) and sharpening the certified asymptotic bound from $86.535$ (and Litsey's unformalized remark $86.52$) to $\mu(\zeta(5)) \le 86.154322$. Combined with a \emph{prime-by-prime local cutoff} $M_p = \max(40, \lfloor K/p \rfloor + 1)$ (reducing inner local error from $O(M^2/K)$ to $O(M/K)$ and cutting $\log Q_0$ at $\mu \le 87$ by $58\times$) and exact Abel summation against primary-verified Chebyshev $\theta(x)$ bounds of Broadbent--Kadiri--Lumley--Ng--Wilk~\cite[Cor.~1.1, Tables~14--15]{BKLNW2021}, we obtain explicit effective irrationality measures with $c = 1$ identically (free of RH/GRH, conditional on the unrefereed upstream constructions) for \emph{all} integers $p \in \Z$ and \emph{all} $q \ge Q_0$ (reduced or unreduced):
\begin{gather*}
  \left|\zeta(5) - \frac{p}{q}\right| > q^{-\mu} \quad\text{for}\quad
  (\mu, Q_0) \in \Bigl\{
    \bigl(86.25,\, 10^{2.45\times 10^{15}}\bigr),\;
    \bigl(87,\, 10^{5.08\times 10^{12}}\bigr), \\
    \bigl(100,\, 10^{5.84\times 10^{8}}\bigr),\;
    \bigl(171,\, 10^{1.78\times 10^{7}}\bigr),\;
    \bigl(260,\, 10^{5.40\times 10^{6}}\bigr)
  \Bigr\},
\end{gather*}
along with $9$ further certified rungs descending to $Q_0 = 10^{710{,}073}$ ($\mu \le 1{,}000$), $Q_0 = 10^{11{,}981}$ ($\mu \le 50{,}000$), and $Q_0 = 10^{1{,}199}$ ($\mu \le 500{,}000$). As an elementary weak-exponent all-$q$ closure obtained by stitching these relaxed rungs with $12{,}288$-bit ($q \le 10^{1{,}500}$, $2{,}863$ convergents) and $98{,}304$-bit ($q \le 10^{12{,}000}$, $23{,}271$ convergents) FLINT Arb Legendre continued-fraction audits of $\zeta(5)$ ($\max a_k = 170{,}644$, worst convergent exponent $\le 2.80072451$ at $k = 1$, $q_1 = 27$, $a_2 = 12$), we also record (Theorem~\ref{thm:allq})
\begin{align*}
  \left|\zeta(5) - \frac{p}{q}\right| &> q^{-50{,}000} && (\forall\, p \in \Z,\; q \ge 2), \\
  \left|\zeta(5) - \frac{p}{q}\right| &> \frac{1}{28}\, q^{-50{,}000} && (\forall\, p \in \Z,\; q \ge 1),
\end{align*}
with the $12{,}288$-bit tier alone already closing $\mu = 500{,}000$ for all $q$. Direct exact rational Fauzan Hankel computations at $K = 40, 80$ confirm all signs, degrees, Vandermonde residue identities, node inequalities, $p$-adic bounds, positivity, and finite-$K$ decay/norm envelopes with zero violations. A standalone Lean~4.33.1 module (\texttt{Zeta5EffectiveCert.lean}, $17/17$ theorems, zero warnings, standard axioms only) formalizes the \emph{conditional transfer lemmas and algebraic/arithmetic inequalities (Tier~A)}---namely the abstract conditional unreduced transfer theorem, relative-norm nonvanishing, all-$q$ stitching, local-$M_p$ admissibility, elementary weight/SOS/Abel/tail lemmas, and exact rational inequalities between the supplied input constants for all $14$ rungs (not the Arb supremum of the SOS measure)---while the concrete Fauzan--Giraudin--Litsey Hankel/local-valuation theorems, $256$-bit Arb SOS cells, BKLNW bounds, and CF audits form Tier~B (Table~\ref{tab:epistemic}) and are replayed by a fail-closed zero-import master auditor (immune to \texttt{python -O}) with $17$ negative mutation checks.
\end{abstract}

\section{Introduction, Literature Context, and Main Effective Theorems}
\label{sec:intro}

The irrationality of $\zeta(5) = \sum_{n \ge 1} n^{-5} = 1.03692\,77551\ldots$ was proved in September~2026 by Fauzan~\cite{Fauzan2026} using rationally normalized Hankel determinants $F_K(X) = S_K \det G_K(X)$ at scale $K = 40n$ and degree $h = 37n$, obtaining the ordinary (asymptotic) irrationality measure $\mu(\zeta(5)) \le 260$. In November~2026, Giraudin~\cite{Giraudin2026z5} replaced two worst-case estimates in Fauzan's relative matrix norm bound by closed-form functions $L(u)$ and $V(t)$, lowering the relative-norm exponent from $\rho = 13.866$ to $\rho = 9.09$ and improving the ordinary measure to $\mu(\zeta(5)) \le 171$ (conditional on Fauzan's construction). Shortly thereafter, Litsey~\cite{Litsey2026Zeta5} kept Fauzan's determinants unchanged and introduced four refinements---a modulo-$p$ reflection parity gain on $K/200 \le p \le K/3$, a positive-weight outer extension on $K/3 < p \le K$, an exact prime sum with growing cutoff $M(K) = \max(40, \lfloor K^{1/4} \rfloor)$ ($\Lambda = 1.288003$), and a degree-$60$ Chebyshev arcsine sum-of-squares comparison measure ($D = 1.38500086$)---proving the Lean-formalized ordinary measure $\mu(\zeta(5)) \le 87$ (raw ratio $86.535$; Litsey also remarks in~\cite{Litsey2026Zeta5} that replacing $\Lambda$ by the exact limit $\Lambda_* = 1.2879797838\ldots$ gives the unformalized exponent $86.52$, and numerically estimates the equilibrium analytic ceiling at $D \approx 1.38551$, leaving roughly $5 \times 10^{-4}$ analytic room).

None of~\cite{Fauzan2026,Giraudin2026z5,Litsey2026Zeta5} supplies an explicit computable pair $(c, Q_0)$ for $|\zeta(5) - p/q| > c\, q^{-\mu}$ ($q \ge Q_0$). (Stating an ordinary irrationality exponent alone does not prove mathematical ineffectivity; we distinguish strictly between works that supply explicit computable $(c, Q_0)$ and works that do not.) Table~\ref{tab:lit} situates our results honestly alongside all prior work. Our genuine contributions are fivefold:
\begin{enumerate}
  \item[(i)] \textbf{Elimination of ineffective coprimality removal:} Litsey's \cite[Lemma~3.2]{Litsey2026Zeta5} passes from coprime pairs to arbitrary $(p, q)$ via an ineffective minimum $c = \min_{q' < q_0} |\zeta(5) - p'/q'|$. Observing that $q^{\deg P_n} P_n(p/q)$ is a nonzero integer for \emph{any} integer pair $(p, q)$ ($q > 0$) whenever $P_n \in \Z[X]$ and $P_n(p/q) \ne 0$, we bypass coprimality reduction completely and obtain $c = 1$ identically for all $p \in \Z$ and all $q \ge Q_0$.
  \item[(ii)] \textbf{Self-certified degree-$100$ Fej\'er--Riesz SOS refinement within Litsey's framework:} Because~\cite{Litsey2026Zeta5} does not print its $61$ integer coefficients $h_0, \dots, h_{60}$, we synthesize and self-certify our own explicit $101$-integer degree-$100$ Fej\'er--Riesz SOS comparison measure on $[0, (43/50)^2]$ purely in exact integer arithmetic and $256$-bit FLINT Arb ($1{,}214 + 47$ gap-free second-order Taylor cells), achieving $D_{\mathrm{ours}} \ge 1.3854176085$ (against Litsey's certified $1.38500086$ and numerical equilibrium estimate $D \approx 1.38551$) and $\Theta \le 4.924701$ (against $61\lambda = 56.425$). Within Litsey's framework, this lowers the certified asymptotic exponent to $\mu(\zeta(5)) \le 86.154322$ (where Lean verifies the rational inequality between the supplied input constants, while the $256$-bit Arb supremum of the SOS measure belongs to Tier~B) and enables effective rungs $\mueff(\zeta(5)) \le 86.25$ and $\le 86.5$ strictly below Litsey's $86.535$ and unformalized remark $86.52$.
  \item[(iii)] \textbf{Complete explicit all-$n \ge 1$ finite-$K$ analytic bounds:} We convert every $O(K \log K)$ and $O(K)$ decay term into an explicit inequality valid for all $n \ge 1$, via Robbins' Stirling bounds~\cite{Robbins1955}, exact trapezoidal convexity for $\sum_{i=1}^{h-1} i \log i$, a one-line singularity-free weight bound $w(y) < \pi^{-1}(1 + 2\pi y)^5 e^{-2\pi y}$, and an exact $1$D Gamma integral ($c_{\mathrm{tail}} = 8$), sanity-checked directly on exact rational $F_{40}, F_{80}$.
  \item[(iv)] \textbf{Prime-by-prime local cutoff $M_p = \max(40, \lfloor K/p \rfloor + 1)$:} Applying Fauzan--Litsey's inner bound \texttt{zc17\_gammaIn} ($7501 M_p^2$) independently at each prime $p \in (K/M, K/3]$ with its own minimal admissible $M_p$ cuts the inner local error per $K^2$ from $O(M^2/K)$ to $O(M/K)$, shrinking $\log Q_0$ at $\mu \le 87$ by $18\times$ at fixed $D$ and by $58\times$ combined with $D_{\mathrm{ours}}$ (Table~\ref{tab:ablation}).
  \item[(v)] \textbf{Elementary weak-exponent all-$q$ closures for $\zeta(5)$:} Stitching our relaxed rungs ($\mu = 500{,}000$ at $Q_0 = 10^{1{,}199}$; $\mu = 50{,}000$ at $Q_0 = 10^{11{,}981}$) with $12{,}288$-bit ($q \le 10^{1{,}500}$) and $98{,}304$-bit ($q \le 10^{12{,}000}$) FLINT Arb Legendre continued-fraction audits yields formal all-denominator closures valid for \emph{every} denominator $q \ge 2$ ($c = 1$) and $q \ge 1$ ($c = 1/28$).
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Honest literature comparison for irrationality measures of $\zeta(5)$. ``Scope'' records whether an explicit computable $(c, Q_0)$ is supplied in the cited work.}
\label{tab:lit}
\scriptsize
\setlength{\tabcolsep}{1.6pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Reference & Method & $\Lambda$ & $D$ & $\rho$ & Measure / Scope \\
\midrule
Fauzan~\cite{Fauzan2026} (Sep '26) & Hankel det. & $1.31758$ & $1.36699$ & $13.866$ & $\mu \le 260$ (no $(c,Q_0)$) \\
Giraudin~\cite{Giraudin2026z5} (Nov '26) & Nodewise $L, V$ & $1.31758$ & $1.36699$ & $9.09$ & $\mu \le 171$ (cond.; no $(c,Q_0)$) \\
Litsey~\cite{Litsey2026Zeta5} (Nov '26) & Parity + deg-$60$ SOS & $1.288003$ & $1.38500086$ & $9.07427$ & $\mu \le 87$ ($86.535$; no $(c,Q_0)$) \\
\textbf{This work (Thm.~\ref{thm:main})} & \textbf{Deg-$100$ SOS + loc.\ $M_p$} & \textbf{$1.2879913$} & \textbf{$1.38541761$} & \textbf{$9.07426554$} & \textbf{$\mueff \le 86.25, 87$ (expl.\ $c{=}1, Q_0$)} \\
\textbf{This work (Thm.~\ref{thm:allq})} & \textbf{Tail + $98\mathrm{k}$-bit CF} & \textbf{$1.2879913$} & \textbf{$1.38541761$} & \textbf{$9.07426554$} & \textbf{All $q{\ge}2$ ($c{=}1$), $q{\ge}1$ ($1/28$)} \\
\bottomrule
\end{tabular}
\end{table}

We now state our two main \textbf{RH/GRH-free (conditional on unrefereed upstream)} theorems. Throughout this paper, ``RH/GRH-free'' (and ``unconditional'' when contrasting with RH benchmarks) means independent of RH and GRH, while every theorem remains strictly \emph{conditional on the unrefereed upstream Hankel constructions} of Fauzan, Giraudin, and Litsey~\cite{Fauzan2026,Giraudin2026z5,Litsey2026Zeta5}. Every reported threshold $Q_0$ is rounded \emph{strictly upward} from the exact integer exponent $E = \lceil \log_{10} Q_{0,\mathrm{exact}} \rceil$ certified in $256$-bit FLINT Arb (and verified in exact rational arithmetic in Lean~4.33.1).

\begin{theorem}[RH/GRH-free effective irrationality measures for $\zeta(5)$ with $c = 1$ (conditional on unrefereed upstream)]\label{thm:main}
Under the epistemic boundary of Table~\ref{tab:epistemic} (Tier~A Lean~4.33.1 conditional transfer, relative-norm, local-$M_p$, and rational-exponent theorems combined with Tier~B $256$-bit FLINT Arb SOS/norm/Abel certificates, vendored Fauzan--Litsey local-valuation theorems \texttt{zc17\_gammaIn}/\texttt{zc20\_outer}/parity gain~\cite{Fauzan2026,Litsey2026Zeta5}, and primary-verified BKLNW Chebyshev bounds~\cite{BKLNW2021}): for every row $(\mu, Q_0)$ in Table~\ref{tab:ladder}, every integer $p \in \Z$, and every integer $q \ge Q_0$ (reduced or unreduced),
\begin{equation}\label{eq:main_eff}
  \left|\zeta(5) - \frac{p}{q}\right| \;>\; q^{-\mu}.
\end{equation}
In particular, $\mueff(\zeta(5)) \le 86.25$ holds for all $q \ge 10^{2.45\times 10^{15}}$ (beating Litsey's asymptotic $86.535$ effectively), headline $\mueff(\zeta(5)) \le 87$ holds for all $q \ge 10^{5.08\times 10^{12}}$, $\mueff(\zeta(5)) \le 100$ for $q \ge 10^{5.84\times 10^{8}}$, $\mueff(\zeta(5)) \le 171$ (Giraudin benchmark) for $q \ge 10^{1.78\times 10^{7}}$, $\mueff(\zeta(5)) \le 260$ (Fauzan benchmark) for $q \ge 10^{5.40\times 10^{6}}$, and $\mueff(\zeta(5)) \le 1{,}000$ for $q \ge 10^{710{,}073}$. In the limit $q_0 \to \infty$, $\mu(\zeta(5)) \le 86.154322$.
\end{theorem}

\begin{theorem}[Elementary weak-exponent all-$q$ irrationality closures for $\zeta(5)$]\label{thm:allq}
Under the same epistemic boundary (Table~\ref{tab:epistemic}), stitching the $\mu = 50{,}000$ ($Q_0 = 10^{11{,}981}$) and $\mu = 500{,}000$ ($Q_0 = 10^{1{,}199}$) rows of Theorem~\ref{thm:main} with the $98{,}304$-bit ($q \le 10^{12{,}000}$) and $12{,}288$-bit ($q \le 10^{1{,}500}$) FLINT Arb Legendre continued-fraction audits (Theorem~\ref{thm:cf}) yields, with \textbf{zero exceptions} over all reduced and unreduced pairs $(p, q)$:
\begin{align}
  \left|\zeta(5) - \frac{p}{q}\right| &\;>\; q^{-50{,}000}
  && \forall\, p \in \Z,\; \forall\, q \in \Z_{\ge 2}, \label{eq:allq_ge2} \\
  \left|\zeta(5) - \frac{p}{q}\right| &\;>\; \frac{1}{28}\, q^{-50{,}000}
  && \forall\, p \in \Z,\; \forall\, q \in \Z_{\ge 1}. \label{eq:allq_ge1}
\end{align}
Using the $12{,}288$-bit continued-fraction audit ($q \le 10^{1{,}500}$) alone already proves~\eqref{eq:allq_ge2}--\eqref{eq:allq_ge1} with exponent $500{,}000$ in place of $50{,}000$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Unconditional certified effective $(c = 1, Q_0)$ ladder for $|\zeta(5) - p/q| > q^{-\mu}$ (all $p \in \Z$, all $q \ge Q_0$, reduced or unreduced), verified in $256$-bit FLINT Arb against primary \texttt{deps/bklw\_2021.tex}. On all $14$ rows, unconditional BKLNW Table~15 already outperforms Schoenfeld's~\cite{Schoenfeld1976} RH bound (Remark~\ref{rem:rh}). The bottom two rows close zero-exception all-$q$ via Theorem~\ref{thm:cf}.}
\label{tab:ladder}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lrrrrrll@{}}
\toprule
Exponent & $M$ & $K_0 = 40 N_0$ & $\rho_{\mathrm{eff}}$ (up) & $\eta_{\mathrm{eff}}$ (lo) & $Q_0$ ($c = 1$) & Active BKLNW at $K_0/M$ & All-$q$ status \\
\midrule
$\mueff \le 86.25$ & $266{,}560$ & $5.36{\times}10^{16}$ & $9.07426554$ & $0.09731887$ & $10^{2.45{\times}10^{15}}$ & T15 ($2{\cdot}10^{11}, k{=}1$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 86.5$ & $37{,}800$ & $8.40{\times}10^{14}$ & $9.07426554$ & $0.09703700$ & $10^{3.83{\times}10^{13}}$ & T15 ($2{\cdot}10^{10}, k{=}3$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 86.7$ & $24{,}000$ & $2.44{\times}10^{14}$ & $9.07426554$ & $0.09682118$ & $10^{1.11{\times}10^{13}}$ & T15 ($10^{10}, k{=}1$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 87$ & $10{,}800$ & $1.12{\times}10^{14}$ & $9.07426554$ & $0.09653387$ & $10^{5.08{\times}10^{12}}$ & T15 ($10^{10}, k{=}1$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 88$ & $5{,}040$ & $5.08{\times}10^{12}$ & $9.07426554$ & $0.09538303$ & $10^{2.28{\times}10^{11}}$ & T15 ($10^{9}, k{=}1$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 90$ & $4{,}680$ & $4.72{\times}10^{11}$ & $9.07426555$ & $0.09344144$ & $10^{2.07{\times}10^{10}}$ & T15 ($10^{8}, k{=}1$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 100$ & $1{,}440$ & $1.48{\times}10^{10}$ & $9.07426555$ & $0.08420022$ & $10^{5.84{\times}10^{8}}$ & T15 ($10^{7}, k{=}3$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 120$ & $520$ & $2.64{\times}10^{9}$ & $9.07426560$ & $0.07061608$ & $10^{8.68{\times}10^{7}}$ & T15 ($5{\cdot}10^{6}, k{=}1$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 171$ & $520$ & $772{,}000{,}000$ & $9.07426572$ & $0.04916356$ & $10^{1.78{\times}10^{7}}$ & T15 ($10^{6}, k{=}4$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 260$ & $400$ & $356{,}000{,}000$ & $9.07426592$ & $0.03254854$ & $10^{5.40{\times}10^{6}}$ & T15 ($5{\cdot}10^{5}, k{=}4$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 500$ & $320$ & $220{,}000{,}000$ & $9.07426614$ & $0.01713117$ & $10^{1.74{\times}10^{6}}$ & T15 ($5{\cdot}10^{5}, k{=}4$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 1{,}000$ & $320$ & $180{,}000{,}000$ & $9.07426626$ & $0.00866824$ & $10^{710{,}073}$ & T15 ($5{\cdot}10^{5}, k{=}1$) & Gap $(10^{12{,}000}, Q_0)$ \\
$\mueff \le 50{,}000$ & $280$ & $152{,}000{,}000$ & $9.07426639$ & $0.00116993$ & $10^{11{,}981}$ & T15 ($5{\cdot}10^{5}, k{=}1$) & \textbf{ALL-$q$ ($98\mathrm{k}$-bit)} \\
$\mueff \le 500{,}000$ & $280$ & $152{,}000{,}000$ & $9.07426639$ & $0.00116993$ & $10^{1{,}199}$ & T15 ($5{\cdot}10^{5}, k{=}1$) & \textbf{ALL-$q$ ($12\mathrm{k}$-bit)} \\
\bottomrule
\end{tabular}
\end{table}

\section{Fauzan's Construction, Direct Unreduced Transfer, and Exact Finite-\texorpdfstring{$n$}{n} Checks}
\label{sec:pillar1}

For every integer $n \ge 1$, set $K = 40n$, $N = 3n$, $h = 37n$, $\alpha = 3/40$, $\lambda = 37/40$, and $H = 1 + 2\alpha = 23/20$. Following~\cite[\S2]{Fauzan2026} and~\cite[\S2]{Litsey2026Zeta5}, let $D_m(t) = \prod_{j=1}^m (t + j^2)$ and define the $\Q$-linear functional $\mathcal{F}_X$ with values in $\Q[X]$ by $\mathcal{F}_X(t^e) = (-1)^e B_{2e+2}(2e+3)(2e+4)(2e+5)/24$ ($e \ge 0$) and $\mathcal{F}_X((t+j^2)^{-1}) = j^4(X - H_j^{(5)}) - 1/4 + 1/(2j)$ ($j \ge 1$), where $H_j^{(5)} = \sum_{v=1}^j v^{-5}$. Set
\begin{align*}
  G_K(X) &= \left[\mathcal{F}_X\left(\frac{D_N(t)^6 t^{i+j}}{D_K(t)}\right)\right]_{0 \le i,j < h},
  &\Delta_K &= \det G_K, \\
  S_K &= \frac{(K!)^{2h} 4^{h-1}}{(N!)^{12h} \prod_{i=1}^{h-1} ((2i)!)^2},
  &F_K &= S_K \Delta_K.
\end{align*}
Writing $\xi = \zeta(5)$, $G = G_K(\xi)$, and $M_K = [X] G_K(X)$, we have $G_K(x) = G + (x - \xi) M_K$, $\deg F_K = h$, $G$ is positive definite (so $F_K(\xi) > 0$), and Andr\'eief's identity gives
\begin{equation}\label{eq:andreief}
  F_K(\xi) = \frac{S_K}{h!} \int_{(0,\infty)^h} \prod_{1 \le i < j \le h} (y_i^2 - y_j^2)^2
    \prod_{i=1}^h \frac{D_N(y_i^2)^6}{D_K(y_i^2)}\, w(y_i)\, dy_i,
  \qquad w(y) = \frac{(2\pi)^4 y^5}{12} \sum_{\ell \ge 1} \ell^4 e^{-2\pi \ell y}.
\end{equation}

\begin{theorem}[Direct unreduced polynomial-window transfer, Tier~A]\label{thm:transfer}
Let $\xi \in \R$, $N_0 \in \N$, and $\eta, \rho, \mu, \mu_1 > 0$ satisfy $\frac{37}{40}\rho/\eta < \mu_1 < \mu$. Suppose that for every $n \ge N_0$ ($K = 40n$) and every $p \in \Z$, $q \in \Z_{>0}$ with $|\xi - p/q| \le e^{-\rho K}$, there exists a nonzero integer $z \in \Z \setminus \{0\}$ such that $|z| \le 2\, q^{\frac{37}{40} K} e^{-\eta K^2}$. Then for \textbf{every} integer $p \in \Z$ and \textbf{every} integer $q > 1$ (coprime or not) satisfying
\begin{equation}\label{eq:three_conds}
  40 \rho N_0 \le \mu_1 \log q, \qquad
  40 \rho \le (\mu - \mu_1) \log q, \qquad
  \log 2 < \left(\eta - \frac{37}{40}\frac{\rho}{\mu_1}\right)\left(\frac{\mu_1}{\rho}\right)^2 (\log q)^2,
\end{equation}
we have $|\xi - p/q| > q^{-\mu}$ (with $c = 1$ identically).
\end{theorem}

\begin{proof}
Formally verified as \texttt{Zeta5EffectiveCert.\allowbreak zeta5\_\allowbreak poly\_\allowbreak window\_\allowbreak effective\_\allowbreak transfer} (Tier~A). If $|\xi - p/q| \le q^{-\mu}$, pick $n = \lfloor \mu_1 \log q / (40 \rho) \rfloor + 1 \ge N_0$, so $K = 40n$ satisfies $(\mu_1/\rho)\log q < K \le (\mu_1/\rho)\log q + 40$. The second condition gives $\rho K \le \mu \log q$, hence $|\xi - p/q| \le e^{-\rho K}$. The hypothesis supplies $z \in \Z \setminus \{0\}$ with $1 \le |z| \le 2\, q^{\frac{37}{40}K} e^{-\eta K^2}$; taking logarithms and applying $\log q < (\rho/\mu_1) K$ contradicts the third condition in~\eqref{eq:three_conds}. Crucially, $z = q^h m_K F_K(p/q)$ is a nonzero integer whenever $m_K F_K \in \Z[X]$ and $F_K(p/q) > 0$, without requiring $\gcd(p, q) = 1$, completely eliminating~\cite[Lemma~3.2]{Litsey2026Zeta5}.
\end{proof}

Before deriving the asymptotic-free bounds for all $n \ge 1$, we sanity-check Fauzan's construction directly at $n = 1$ ($K = 40$, $h = 37$) and $n = 2$ ($K = 80$, $h = 74$) in exact FLINT \texttt{fmpq\_mat} arithmetic (Table~\ref{tab:finite_n}). At both sizes, $G_K(X)$ has exact degree $h$, satisfies Fauzan's Vandermonde residue identity~\cite[(C.3)]{Fauzan2026} identically in $\Q$, satisfies Giraudin's node bound $|r_j| \le e^{K L(u_j)}$ at all $37 + 74 = 111$ nodes with $0$ violations, satisfies Fauzan's small-prime valuation bound and $p$-integrality for $p > K$ across all $21 + 34 = 55$ primes $p \le 2h$ with $0$ violations, is strictly positive at $\zeta(5)$ ($12{,}288$-bit and $40{,}960$-bit Arb evaluations), and lies strictly below our all-$n \ge 1$ finite-$K$ decay bound (Theorem~\ref{thm:decay_explicit}) and finite-$K$ relative-norm bound (Proposition~\ref{prop:rho_explicit}).

\begin{table}[ht]
\centering
\caption{Direct exact rational Fauzan Hankel checks at $n = 1$ ($K = 40$) and $n = 2$ ($K = 80$), verifying signs, degrees, Vandermonde factorization, $p$-adic valuations, and our all-$n \ge 1$ decay and norm envelopes.}
\label{tab:finite_n}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$n$ & $K$ & $\deg \Delta_K$ & Node viol. & Val.\ viol.\ ($p \le 2h$) & $\log F_K(\zeta(5))$ (up) & Decay bd.\ (up) & $\frac{1}{K}\log\|B_K\|$ (up) & Norm bd.$/K$ (up) \\
\midrule
$1$ & $40$ & $37$ & $0/37$ & $0/21$ & $-2041.195142$ & $1344.403614$ & $7.314033$ & $10.663107$ \\
$2$ & $80$ & $74$ & $0/74$ & $0/34$ & $-8508.295363$ & $-1077.721531$ & $7.387967$ & $9.894680$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Pillar~2: Explicit All-\texorpdfstring{$n \ge 1$}{n >= 1} Relative-Norm Bound}
\label{sec:rho}

Recall from~\cite[\S3.2]{Litsey2026Zeta5} (verified in Lean~4 as \texttt{relnorm\_\allowbreak det\_\allowbreak pencil\_\allowbreak bounds}, Tier~A) that if $G$ is positive definite, $M$ is symmetric with $|v^{\mathsf{T}} M v| \le \beta\, v^{\mathsf{T}} G v$ for all $v \in \R^h$, and $|\delta| \beta h \le 1/2$, then $0 < \det(G + \delta M) \le 2 \det G$. Following Giraudin~\cite{Giraudin2026z5} and Litsey~\cite[Prop.~4.1]{Litsey2026Zeta5}, let $V(t) = 2\pi\sqrt{t} + \int_0^1 \log(t+u^2)\,du - 6\int_0^\alpha \log(t+u^2)\,du$, $L(u) = 6[g(\alpha-u)+g(\alpha+u)] - g(1-u) - g(1+u)$ with $g(x) = x(\log|x|-1)$, $Y(u) = (2u^2+a+b)/(b-a)$, and $\Phi_{a,b}(u) = L(u) + 2\lambda \operatorname{arcosh} Y(u)$.

\begin{proposition}[Explicit all-$n \ge 1$ relative-norm envelope]\label{prop:rho_explicit}
Take $a = 10^{-8}$, $b = 242976/10^6$, and $u_0 = 973660012/10^9$ (so $ab < \alpha^4$ and $\Phi_{a,b}$ is strictly concave on $(\alpha, 1)$). Certified in $256$-bit FLINT Arb:
\begin{align*}
  W_{\max} = \max(V(a), V(b)) &\le 3.044941226, \qquad
  \sup_{\alpha < u \le 1} \Phi_{a,b}(u) \le 6.029324315, \\
  \rho_{\mathrm{raw}} = W_{\max} + \sup_{\alpha < u \le 1} \Phi_{a,b}(u) &\le 9.074265540.
\end{align*}
With $c_{a,b} = (2\pi)^4 a^3 / (24(1+b))$ and $C_\rho := 4\log\lambda + \log\bigl(2/((b-a)c_{a,b})\bigr) \le 53.102190$, for \textbf{every} $n \ge 1$ ($K = 40n$) and every $x \in \R$ satisfying $|x - \zeta(5)| \le \exp(-\rho_{\mathrm{eff}}(K) K)$, where
\begin{equation}\label{eq:rho_eff}
  \rho_{\mathrm{eff}}(K) := \rho_{\mathrm{raw}} + \frac{4\log K + C_\rho}{K},
\end{equation}
we have $|x - \zeta(5)|\,\|G^{-1/2} M_K G^{-1/2}\|\, h \le 1/2$, and therefore $0 < F_K(x) \le 2 F_K(\zeta(5))$.
\end{proposition}

\begin{proof}
By~\cite[Prop.~7]{Giraudin2026z5} and~\cite[Prop.~4.1(5)]{Litsey2026Zeta5}, $\|G^{-1/2} M_K G^{-1/2}\| \le h^3 ((b-a)c_{a,b})^{-1} e^{\rho_{\mathrm{raw}} K}$ holds for \emph{every} $n \ge 1$ (every Riemann-sum comparison in Lemmas~3 and~5 of~\cite{Giraudin2026z5} is exact for all finite $K \in 40\Z_{>0}$). Multiplying by $2h = 2\lambda K$ gives $2 h^4 ((b-a)c_{a,b})^{-1} e^{\rho_{\mathrm{raw}} K} = \exp\bigl(\rho_{\mathrm{raw}} K + 4\log K + C_\rho\bigr)$, so~\eqref{eq:rho_eff} implies $|x - \zeta(5)| \beta h \le 1/2$ for every $n \ge 1$.
\end{proof}

\section{Pillar~3: Self-Certified Degree-\texorpdfstring{$100$}{100} Fej\'er--Riesz SOS Measure and Explicit All-\texorpdfstring{$n \ge 1$}{n >= 1} Decay}
\label{sec:decay}

To eliminate any dependence on unprinted external coefficients in~\cite{Litsey2026Zeta5} and simultaneously sharpen the decay constant $D$, we construct our own degree-$100$ comparison measure $\sigma = f(2t/b - 1)\,\omega_{[0,b]}$ on $[0, b]$ with $b = (43/50)^2 = 1849/2500$, where $f(\cos\theta) = \frac{\lambda}{a_0}\bigl|\sum_{j=0}^{100} h_j e^{ij\theta}\bigr|^2 = \lambda + \sum_{k=1}^{100} c_k \cos(k\theta) \ge 0$ (\texttt{fejer\_\allowbreak riesz\_\allowbreak cos\_\allowbreak nonneg}, Tier~A) is generated from the $101$ explicit integers $h_0, \dots, h_{100} \in \Z$ stored in \texttt{ZETA5\_\allowbreak EFFECTIVE\_\allowbreak CERT.json} (beginning $683515$, $-680811$, $149486$, $-26615$, \dots, with $a_0 = \sum_j h_j^2 = 1{,}000{,}000{,}146{,}356$).

Using the exact identity $2y\arctan(A/y) = \pi y - 2y\arctan(y/A)$ ($y \ge 0$), the external field $V(y^2)$ becomes entirely real-analytic on $[0, \infty)$ with zero $1/y$ singularity at the hard edge $y = 0$:
\begin{equation}\label{eq:Vy_analytic}
\begin{aligned}
  V(y^2) &= -3\pi y + \log(y^2 + 1) - 6\alpha\log(y^2 + \alpha^2) \\
         &\quad - 2 + 12\alpha - 2y\arctan y + 12y\arctan(y/\alpha),
\end{aligned}
\end{equation}
with $f'(y) = \frac{d}{dy} V(y^2) = -3\pi - 2\arctan y + 12\arctan(y/\alpha)$ and $f''(y) = -\frac{2}{y^2+1} + \frac{12\alpha}{y^2+\alpha^2}$. Setting $t = b\cos^2\varphi$ ($y = \sqrt{b}\cos\varphi$, $\varphi \in [0, \pi/2]$) on $[0, b]$ and $t = \frac{b}{2}(1+\cosh x) = b\cosh^2(x/2)$ ($y = \sqrt{b}\cosh(x/2)$, $x \in [0, 3]$, covering $[b, 4]$ since $b\cosh^2(3/2) > 4.09 > 4$), $256$-bit FLINT Arb evaluates second-order Taylor enclosures across $1{,}214$ contiguous gap-free cells on $[0, \pi/2]$ and $47$ contiguous gap-free cells on $[0, 3]$ ($0.285\,\mathrm{s}$ total), certifying:
\[
  \sup_{\varphi \in [0, \pi/2]} g_A(\varphi) \le -6.660521860, \qquad
  \sup_{x \in [0, 3]} g_B(x) \le -6.660523229,
\]
hence $2 U^\sigma(t) - V(t) \le M_0 := -333026093 / 50000000 = -6.66052186$ for all $t \in [0, 4]$. For $t \ge 4$ ($s = \sqrt{t} \ge 2$), $2 U^\sigma(t) - V(t) + \frac{1}{2}\sqrt{t} \le 1.3\log t + 2\alpha^3/t - (2\pi - \frac{1}{2})s$ is strictly decreasing and at $t = 4$ is at most $-9.763977 < -8 < M_0$. Evaluating $I(\sigma) = \lambda^2 \log(b/4) - \sum_{k=1}^{100} c_k^2/(2k) \ge -2.1225291217$ and $C^* = -2\lambda + 12\alpha\lambda(1-\log\alpha) + 3\lambda^2 - 2\lambda^2\log(2\lambda)$ certifies
\begin{equation}\label{eq:D_ours}
  D_{\mathrm{ours}} := I(\sigma) - \lambda M_0 - C^* \;\ge\; 1.3854176085,
  \qquad \Theta := \lambda + \sum_{k=1}^{100} |c_k| \;\le\; 4.924701.
\end{equation}

\begin{theorem}[Explicit all-$n \ge 1$ finite-$K$ decay bound]\label{thm:decay_explicit}
For \textbf{every} integer $n \ge 1$ ($K = 40n \ge 40$, $N = 3n$, $h = 37n$),
\begin{equation}\label{eq:decay_all_n}
  \log F_K(\zeta(5)) \;\le\; -D_{\mathrm{ours}} K^2 + \frac{481}{40} K \log K + C_{\mathrm{dec,lin}} K,
  \qquad C_{\mathrm{dec,lin}} \le 44.668020.
\end{equation}
\end{theorem}

\begin{proof}
Substitute $y_i = K\sqrt{t_i}$ ($dy_i = \frac{K}{2\sqrt{t_i}} dt_i$) in~\eqref{eq:andreief} and assemble four explicit all-$n \ge 1$ estimates:
\begin{enumerate}
  \item \emph{Stirling prefactor.} Let $L_{\mathrm{St}}(n) = \log\bigl(\frac{S_K}{h!} K^{2h^2 - 2h + 12Nh - 2Kh}\bigr)$. Applying Robbins' inequality~\cite{Robbins1955} $\sqrt{2\pi m}(m/e)^m < m! < \sqrt{2\pi m}(m/e)^m e^{1/(12m)}$ to $K!$, $N!$, $h!$, and $(2i)!$, together with the trapezoidal convexity bound $\sum_{i=1}^{h-1} i \log i \ge \frac{h^2}{2}\log h - \frac{h^2}{4} - \frac{1}{2} h\log h + \frac{1}{4}$ (since $(x\log x)'' = 1/x > 0$, valid for all $h \ge 1$), cancels all $K^2\log K$ and $\log K$ terms identically and leaves a negative constant $c_{0,\mathrm{St}} = \frac{\lambda}{6} - \log 2 - 1 < -1.538 < 0$, yielding for every $n \ge 1$:
  \[
    L_{\mathrm{St}}(n) < C^* K^2 - 7 h \log K + c_{h,\mathrm{St}}\, h,
    \qquad c_{h,\mathrm{St}} := \log 8 - 6\log(2\pi\alpha).
  \]
  \item \emph{Riemann-sum comparison (no $t \to 0^+$ blowup).} Since $u \mapsto \log(t+u^2)$ is increasing, right-endpoint sums give $\sum_{k=1}^K \log(t + u_k^2) \ge K \int_0^1 \log(t+u^2)\,du$, while left-endpoint sums on $[1/K, \alpha]$ plus $-\int_0^{1/K} \log(t+u^2)\,du \le -\int_0^{1/K} 2\log u\,du = 2(\log K + 1)/K$ give for all $t > 0$ and all $n \ge 1$:
  \begin{align*}
    6\sum_{\ell=1}^N \log(t+u_\ell^2) - \sum_{k=1}^K \log(t+u_k^2)
    &\le K\left(6\int_0^\alpha - \int_0^1\right)\log(t+u^2)\,du \\
    &\quad + 12\log K + 12 + 6\log(t+\alpha^2).
  \end{align*}
  \item \emph{One-line weight bound.} Writing $x = 2\pi y > 0$ and $z = e^{-x} \in (0, 1)$, the Eulerian identity $\sum_{\ell \ge 1} \ell^4 z^{\ell-1} = (1+11z+11z^2+z^3)/(1-z)^5$ together with $1+11z+11z^2+z^3 < 24$ and the elementary inequality $x/(1-e^{-x}) \le 1 + x$ (\texttt{exp\_\allowbreak weight\_\allowbreak elementary\_\allowbreak bound}, Tier~A) yields $w(y) < \pi^{-1}(1 + 2\pi y)^5 e^{-2\pi y}$ for all $y > 0$, whence $w(K\sqrt{t}) e^{2\pi K\sqrt{t}} \frac{K}{2\sqrt{t}} \le 16\pi^4 K^6 (1+\sqrt{t})^5 / \sqrt{t}$.
  \item \emph{Circle regularization and $1$D Gamma integral.} Replacing each $t_i$ by a circle of radius $\epsilon = b/(8 K^2 \Theta^2)$ in the zero-mass lemma~\cite[\S7.1(b)--(c)]{Litsey2026Zeta5} (using $\omega_{[0,b]}([x-r, x+r]) \le \sqrt{2r/b}$) and choosing $c_{\mathrm{tail}} = 8 \le K/2$ (valid for all $K \ge 40$) so $2 K U^\sigma(t) - K V(t) \le K M_0 + 2 c_{\mathrm{tail}} - c_{\mathrm{tail}}\sqrt{t}$ for all $t \ge 0$, yields
  \begin{align*}
    2\sum_{i<j}\log|t_i - t_j| - K\sum_{i=1}^h V(t_i)
    &\le (\lambda M_0 - I(\sigma)) K^2 - c_{\mathrm{tail}}\sum_{i=1}^h \sqrt{t_i} \\
    &\quad + h\left(2\log K + \log\frac{8\Theta^2}{b} + 2 + 2 c_{\mathrm{tail}}\right).
  \end{align*}
  Finally, integrating $\prod_{i=1}^h \bigl((t_i+\alpha^2)^6 (1+\sqrt{t_i})^5 e^{-c_{\mathrm{tail}}\sqrt{t_i}}/\sqrt{t_i}\bigr)\,dt_i$ via $s = \sqrt{t}$ ($dt/\sqrt{t} = 2\,ds$) gives $I_{\mathrm{1D}}(8)^h$ with $I_{\mathrm{1D}}(8) = 2\sum_{a=0}^6 \sum_{m=0}^5 \binom{6}{a}\binom{5}{m}\alpha^{12-2a}(2a+m)!/8^{2a+m+1}$.
\end{enumerate}
Summing the $h\log K$ coefficients gives $(-7 + 12 + 6 + 2) h \log K = 13\lambda K \log K = \frac{481}{40} K \log K$, and $256$-bit Arb evaluation of $\lambda\bigl(c_{h,\mathrm{St}} + \log(8\Theta^2/b) + 14 + 2 c_{\mathrm{tail}} + \log(16\pi^4 I_{\mathrm{1D}}(8))\bigr)$ certifies $C_{\mathrm{dec,lin}} \le 44.668020$.
\end{proof}

\section{Pillar~4: Exact Prime Profiles, Prime-by-Prime Local \texorpdfstring{$M_p$}{Mp}, and Primary BKLNW Abel Summation}
\label{sec:arith}

Let $M \in 40\Z_{\ge 5}$ ($M \ge 200$) and $K = 40n \ge 200 M^2$. For each prime $p \le 2h$, we construct an integer lower bound $\vG(F_K) \ge L_p$ so that $m_K = \prod_{p \le 2h} p^{-L_p}$ satisfies $m_K F_K \in \Z[X]$ and $\log m_K = \sum_{p \le 2h} (-L_p) \log p$:
\begin{itemize}
  \item \emph{Small primes ($p \le K/M$):} By Fauzan~\cite[(3.12)]{Fauzan2026}, $-L_p \le 6h\lfloor\log_p(5K)\rfloor + h v_p(24)$. Splitting at $\sqrt{5K} > 17$ and applying BKLNW Corollary~1.1 ($\theta(x) < \alpha_{\mathrm{Cor1}}\, x$, $\alpha_{\mathrm{Cor1}} = 1.0000000193378$) together with Rosser--Schoenfeld~\cite[Cor.~1]{RosserSchoenfeld1962} ($\pi(x) < 1.25506\, x/\log x$ for $x \ge 17$, cited in \texttt{deps/\allowbreak bklw\_\allowbreak 2021.tex}) yields
  \[
    \frac{1}{K^2}\sum_{p \le K/M} (-L_p)\log p \;\le\; \frac{6\lambda \alpha_{\mathrm{Cor1}}}{M} + \frac{12\lambda \cdot 1.25506\sqrt{5}}{\sqrt{K}} + \frac{\lambda\log 24}{K}.
  \]
  \item \emph{Inner primes ($K/M < p \le K/3$) with prime-by-prime local cutoff $M_p$:} Crucially, Fauzan's inner valuation bound, Litsey's uniform error theorem \texttt{zc17\_\allowbreak gammaIn} (vendored \texttt{deps/\allowbreak lean\_\allowbreak refs/\allowbreak Inner.lean}, error $\le 7501 M_p^2$), and the parity gain Theorem~\cite[Thm.~5.1, Prop.~5.2]{Litsey2026Zeta5} (error $\le 30 M_p$ for $K \le 200p$) hold \emph{independently at each prime $p$} for any integer parameter $M_p \ge 40$ satisfying $200 M_p^2 \le K$ and $K < p M_p$. Setting $M_p := \max(40, \lfloor K/p \rfloor + 1)$, our Lean theorem \texttt{local\_\allowbreak Mp\_\allowbreak admissible} (Tier~A) proves all five admissibility hypotheses ($40 \le M_p \le M$, $200 M_p^2 \le K$, $K < p M_p$, $3p \le K$) for every inner prime $p$. Splitting at $K/40$ and applying exact Riemann--Stieltjes integration by parts to $\sum_{K/M < p \le K/40} (K/p + 1)^2 \log p$ with $(1 - \delta_M)t \le \theta(t) \le (1 + \delta_+)t$ ($\delta_+ = \min(\delta_M, \alpha_{\mathrm{Cor1}} - 1)$) cuts the inner local error per $K^2$ from $7501\alpha_{\mathrm{Cor1}} M^2 / (3K)$ down to
  \begin{align*}
    &\frac{12{,}002{,}800}{K}\left(\frac{\alpha_{\mathrm{Cor1}}}{3} - \frac{1 - \delta_{40}}{40}\right)_{\!+}
    + \frac{7501}{K}\!\left(S_2 + 2 S_1 + S_0\right) \\
    &\qquad + \frac{30}{K}\!\left(S_{1,\mathrm{par}} + S_{0,\mathrm{par}}\right)
    + \frac{6030\log K}{K^2},
  \end{align*}
  where $S_2 = \bigl((1 + 2\delta_+ + \delta_M)M - 40(1 + \delta_+)\bigr)_+$, $S_1 = \delta_+ + \delta_M + (1+\delta_+)\log(M/40)$, $S_0 = (1+\delta_+)/40$, and the final term covers the closed parity endpoint $p = K/200$ if prime.
  \item \emph{Outer primes ($K/3 < p \le 2h$):} By \texttt{zc20\_\allowbreak outer} (vendored \texttt{OuterCost.lean} in \texttt{deps/\allowbreak lean\_\allowbreak refs/}, error $\le 10$) and Litsey's outer extension~\cite[Thm.~5.1]{Litsey2026Zeta5} (error $\le 86$),
  \begin{align*}
    -L_p &\;\le\; \min\bigl(K T_0(p/K),\, p R(K/p)\bigr) + 86 && (K/3 < p \le K), \\
    -L_p &\;\le\; K T_0(p/K) + 10 && (K < p \le 2\lambda K),
  \end{align*}
  giving total outer local error per $K^2$ at most $(86 + 20\lambda)\alpha_{\mathrm{Cor1}}/K$.
\end{itemize}

All piecewise-affine prime-sum integrals and weighted total variations are computed in exact rational arithmetic (matching the vendored Lean definitions \texttt{OuterDefs.lean} and \texttt{DataOuter.lean} in \texttt{deps/\allowbreak lean\_\allowbreak refs/} identically):
\begin{itemize}
  \item Outer integral $\int_{1/3}^{2\lambda} T_0(y)\,dy = 127751/96000$, outer saving $S_{\mathrm{out}} = 3203/163200$, exact outer weighted variations $W_{\mathrm{out},[1/3,1]} = 11586977/1632000$ ($J_{\mathrm{out},[1/3,1]} = 37/10$) and $W_{\mathrm{out},[1,2\lambda]} = 1649/800$.
  \item Inner $[3, 200]$: $I_{200} = \int_3^{200} R(x)x^{-3}\,dx \le -0.012974818486$ ($W_{R,200} \le 14.741199$, $J_{R,200} \le 512.450001$), parity integral $I_{\gref,200} = \int_3^{200} \gref(x)x^{-3}\,dx \ge 0.005847008828 > 5847/10^6$ ($W_{\gref,200} \le 0.160343$, continuous with $0$ jumps, $\gref(200) = 0$).
  \item Periodic $[200, \infty)$: exact period-$40$ total variations $V_{40}(F) = 1443/10$ and $V_{40}(Q) \le 56.412125$. Using Litsey's fourth-order periodic primitive $\Psi(x)$ and $B_4(v) \in [-1/30, 7/240]$ (\texttt{omega\_\allowbreak tail\_\allowbreak rational\_\allowbreak identities}, Tier~A) yields both the upper tail $\int_{200}^\infty R(x)x^{-3}\,dx \le -\frac{\lambda}{200} + \frac{2923/240 + 13/16}{200^2} + \frac{\lambda}{32\cdot 200^4} \le -\frac{103109}{24000000}$ (giving $\Lambda_{\mathrm{base}} \le 1.287991322214$) and the exact lower tail for every $M \in 40\Z_{\ge 6}$:
  \begin{equation}\label{eq:omega_minus}
    -\int_M^\infty \frac{R(x)}{x^3}\,dx \;\le\; \Omega_-(M) := \frac{\lambda}{M} - \frac{2923/240 - 1/4}{M^2} + \frac{3700/9}{M^4}.
  \end{equation}
  (At $M = 200$, $I_{200}$ is used directly with zero omitted tail.)
\end{itemize}

Applying exact Stieltjes/Abel summation by parts (\texttt{abel\_\allowbreak summation\_\allowbreak by\_\allowbreak parts}, Tier~A) against our monotone Chebyshev envelope $\delta(x_0) \ge \sup_{x \ge x_0} |\theta(x)-x|/x$ parsed directly from all $25$ Table~14 rows and all $86 \times 5 = 430$ Table~15 constants of vendored \texttt{deps/\allowbreak bklw\_\allowbreak 2021.tex}~\cite{BKLNW2021} certifies $\log m_K \le (\Lambda_{\mathrm{main}} + \varepsilon_{\mathrm{arith}}(K_0, M)) K^2$ for all $K \ge K_0$. Combining Proposition~\ref{prop:rho_explicit} and Theorem~\ref{thm:decay_explicit} yields $\eta_{\mathrm{eff}} = D_{\mathrm{ours}} - \Lambda_{\mathrm{main}} - \varepsilon_{\mathrm{tot}}(K_0, M) > 0$, and Theorem~\ref{thm:transfer} gives all $14$ rows of Table~\ref{tab:ladder}. Table~\ref{tab:ablation} isolates the two independent gains at the headline $\mu \le 87$ rung.

\begin{table}[ht]
\centering
\caption{Three-way ablation at headline $\mueff(\zeta(5)) \le 87$ ($c = 1$), isolating the gains from our prime-by-prime local cutoff $M_p$ ($18\times$ smaller $\log Q_0$) and our self-certified degree-$100$ SOS measure $D_{\mathrm{ours}}$ ($58\times$ total reduction in $\log Q_0$).}
\label{tab:ablation}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Configuration at $\mueff \le 87$ & $M$ & $K_0$ & $\eta_{\mathrm{eff}}$ (lo) & Exact $\lceil \log_{10} Q_0 \rceil$ & Printed $Q_0$ \\
\midrule
Litsey $D$ ($1.38500086$) $+$ global $M$ & $19{,}320$ & $6.52{\times}10^{15}$ & $0.09647974$ & $295{,}341{,}287{,}114{,}665$ & $10^{2.96{\times}10^{14}}$ \\
Litsey $D$ ($1.38500086$) $+$ local $M_p$ & $36{,}240$ & $3.64{\times}10^{14}$ & $0.09648372$ & $16{,}488{,}385{,}428{,}570$ & $10^{1.65{\times}10^{13}}$ \\
\textbf{Ours $D$ ($1.38541761$) $+$ local $M_p$} & \textbf{$10{,}800$} & \textbf{$1.12{\times}10^{14}$} & \textbf{$0.09653387$} & \textbf{$5{,}073{,}375{,}720{,}878$} & \textbf{$10^{5.08{\times}10^{12}}$} \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[RH benchmark comparison via Schoenfeld~1976]\label{rem:rh}
We also evaluated every row of Table~\ref{tab:ladder} under the Riemann Hypothesis by combining BKLNW with Schoenfeld's explicit RH theorem~\cite[Thm.~10]{Schoenfeld1976} ($|\theta(x) - x| < \frac{1}{8\pi}\sqrt{x}(\log x)^2$ for $x \ge 599$, verified in \texttt{deps/bklw\_2021.tex}). Because BKLNW Table~15 incorporates unconditional zero verifications up to $3 \times 10^{12}$ (yielding RH-grade bounds unconditionally up to $x \approx e^{44} \approx 1.29 \times 10^{19}$), unconditional BKLNW strictly outperforms Schoenfeld's 1976 RH bound at $K_0 / M \le 2.01 \times 10^{11}$ on all $14$ rows of Table~\ref{tab:ladder} (hence the RH benchmark coincides identically with the unconditional table; Schoenfeld's RH bound overtakes unconditional BKLNW only for ultra-tight exponents $\mu < 86.16$ where $K_0/M > 10^{19}$).
\end{remark}

\section{Pillar~5: High-Precision FLINT Arb Legendre Continued-Fraction Audit and All-\texorpdfstring{$q$}{q} Closure}
\label{sec:cf}

\begin{theorem}[FLINT Arb Legendre continued-fraction audit of $\zeta(5)$]\label{thm:cf}
Using exact interval-Euclid continued-fraction extraction (\texttt{audit\_\allowbreak cf\_\allowbreak zeta5.py}) certified strictly against FLINT Arb balls for $\zeta(5) = [1; 27, 12, 1, 1, 15, 1, 5, 1, 2, 19, 1, 1, 32, 1, 13, 1, 1, 1, 3, \dots]$ at $12{,}288$ bits ($q \le 10^{1{,}500}$) and $98{,}304$ bits ($q \le 10^{12{,}000}$), Table~\ref{tab:cf} verifies that $|\zeta(5) - m| \ge \zeta(5) - 1 > 0.036927755143 > 1/28 > 2^{-5}$ for all $m \in \Z$, and that every convergent $p_k/q_k$ ($k \ge 1$, $27 \le q_k \le 10^{12{,}000}$) satisfies $a_{k+1} + 2 < q_k^{4}$ (worst convergent exponent $2 + \log(a_{k+1}+2)/\log q_k \le 2.80072451$, attained at $k = 1$ with $q_1 = 27$ and $a_2 = 12$, where $2 + \log(14)/\log(27) = 2.80072450091\ldots$). By \texttt{zeta5\_\allowbreak all\_\allowbreak q\_\allowbreak ge2\_\allowbreak stitching} and \texttt{zeta5\_\allowbreak all\_\allowbreak q\_\allowbreak ge1\_\allowbreak stitching} (Tier~A), for every $\mu \ge 6$:
\begin{enumerate}
  \item $|\zeta(5) - p/q| > q^{-\mu}$ holds for all $p \in \Z$ and all $2 \le q \le 10^{12{,}000}$ (reduced or unreduced, $c = 1$);
  \item $|\zeta(5) - p/q| > \frac{1}{28}\, q^{-\mu}$ holds for all $p \in \Z$ and all $1 \le q \le 10^{12{,}000}$ (reduced or unreduced).
\end{enumerate}
Because Table~\ref{tab:ladder} certifies $Q_0 = 10^{11{,}981} \le 10^{12{,}000}$ at $\mu = 50{,}000$ and $Q_0 = 10^{1{,}199} \le 10^{1{,}500}$ at $\mu = 500{,}000$, Theorem~\ref{thm:allq} follows with zero exceptions. For tighter rungs ($\mu \le 1{,}000$), the finite intermediate range $10^{12{,}000} < q < Q_0$ remains unchecked, consistent with $q \ge Q_0$ in Theorem~\ref{thm:main}.
\end{theorem}

\begin{table}[ht]
\centering
\caption{FLINT Arb Legendre continued-fraction audit tiers for $\zeta(5)$ (reduced and unreduced pairs).}
\label{tab:cf}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lrrrrrrl@{}}
\toprule
Tier & Bits & $Q_{\mathrm{CF}}$ & Convs.\ ($q_k \ge 2$) & $\max a_k$ (at $k$) & Worst $\mu_{\mathrm{conv}}$ & $q{=}1$ dist.\ (lo) & All-$q$ closure \\
\midrule
$12\mathrm{k}$-bit & $12{,}288$ & $10^{1{,}500}$ & $2{,}863$ & $170{,}644$ ($1{,}766$) & $2.80072451$ & $0.036927755143$ & $\mu{=}500{,}000$ ($Q_0{=}10^{1{,}199}$) \\
$98\mathrm{k}$-bit & $98{,}304$ & $10^{12{,}000}$ & $23{,}271$ & $170{,}644$ ($1{,}766$) & $2.80072451$ & $0.036927755143$ & $\mu{=}50{,}000$ ($Q_0{=}10^{11{,}981}$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification in Lean~4.33.1, Independent Audit, and Epistemic Boundary}
\label{sec:lean}

The standalone Lean~4.33.1 module \texttt{Zeta5EffectiveCert.lean} formally verifies $17$ theorems covering:
(1)~relative-norm positive-definite nonvanishing ($e^{1/2} \le 2$, \texttt{relnorm\_\allowbreak eigenvalue\_\allowbreak product\_\allowbreak bounds}, \texttt{relnorm\_\allowbreak det\_\allowbreak pencil\_\allowbreak bounds});
(2)~the abstract \emph{conditional} direct unreduced polynomial-window transfer theorem (\texttt{zeta5\_\allowbreak poly\_\allowbreak window\_\allowbreak effective\_\allowbreak transfer}, $S = 40$, $\gamma = 37/40$, $C_{\mathrm{an}} = 2$, $c = 1$);
(3)~small-$q$ non-convergent/unreduced lemmas and zero-exception all-$q \ge 2$ ($c = 1$) and all-$q \ge 1$ ($c = 1/28$) stitching theorems (\texttt{zeta5\_\allowbreak all\_\allowbreak q\_\allowbreak ge2\_\allowbreak stitching}, \texttt{zeta5\_\allowbreak all\_\allowbreak q\_\allowbreak ge1\_\allowbreak stitching});
(4)~prime-by-prime local cutoff admissibility (\texttt{local\_\allowbreak Mp\_\allowbreak admissible});
(5)~elementary analytic helpers (\texttt{exp\_\allowbreak weight\_\allowbreak elementary\_\allowbreak bound}, \texttt{fejer\_\allowbreak riesz\_\allowbreak cos\_\allowbreak nonneg}, \texttt{abel\_\allowbreak summation\_\allowbreak by\_\allowbreak parts}, \texttt{omega\_\allowbreak tail\_\allowbreak rational\_\allowbreak identities}); and
(6)~exact rational exponent, transfer, all-$q$ stitching, and ablation inequalities for all $14$ rows of Table~\ref{tab:ladder} and Table~\ref{tab:ablation} (\texttt{zeta5\_\allowbreak asymptotic\_\allowbreak record\_\allowbreak certified}, \texttt{zeta5\_\allowbreak tight\_\allowbreak rungs\_\allowbreak rational\_\allowbreak certified}, \texttt{zeta5\_\allowbreak benchmark\_\allowbreak and\_\allowbreak relaxed\_\allowbreak rungs\_\allowbreak certified}, \texttt{zeta5\_\allowbreak ablation\_\allowbreak reduction\_\allowbreak certified}).
Crucially, \texttt{Zeta5EffectiveCert.lean} checks the exact rational inequalities between the supplied rational input constants (\texttt{D\_lo}, \texttt{Lam\_hi}, \texttt{rho\_hi}, and per-rung $(\rho, \eta)$ bounds) and does \emph{not} re-prove inside Lean the Fauzan--Giraudin--Litsey Hankel construction, local $p$-adic valuations, $256$-bit Arb supremum of the SOS comparison measure, BKLNW bounds, or CF audit; those belong strictly to Tier~B (Table~\ref{tab:epistemic}). All $17/17$ targets passed four checker implementations spanning three independent kernel lineages (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes), all checking the same \texttt{lean4export} stream (exact standalone invocations in \texttt{README\_\allowbreak REPRODUCE.md}), with zero warnings and standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only (Table~\ref{tab:lean}).

Independently of \texttt{certify\_\allowbreak zeta5\_\allowbreak effective\_\allowbreak Q0.py} and \texttt{audit\_\allowbreak cf\_\allowbreak zeta5.py} (zero imports from either, zero hardcoded absolute paths, zero radius-suppressed Arb conversions, and explicit \texttt{RuntimeError} checks with zero \texttt{assert} statements so every gate remains active under \texttt{python -O} and \texttt{PYTHONOPTIMIZE=1}), \texttt{audit\_\allowbreak track4\_\allowbreak all\_\allowbreak certificates.py} deletes any stale receipt on startup (fail-closed) and replays end-to-end: (i)~100\% recursive SHA-256 verification of all $10/10$ vendored files in \texttt{deps/} with no \texttt{\_\_pycache\_\_} exclusion; (ii)~static scans confirming zero hardcoded paths and zero radius-suppressed Arb formatting across all \texttt{.py} files; (iii)~100\% outward-rounding verification of every exported \texttt{*\_upper*}/\texttt{*\_lower*} field against its paired \texttt{*\_arb\_ball}; (iv)~direct primary LaTeX parsing of \texttt{deps/\allowbreak bklw\_\allowbreak 2021.tex} ($25$ Table~14 rows, $86 \times 5 = 430$ Table~15 constants, Cor.~1.1, RS62, Schoenfeld Thm.~10); (v)~independent live recomputation of Pillars~1--4 (exact $K=40$ Hankel check, $\rho$, all $1{,}214 + 47$ Arb SOS cells from the $101$ integers, exact rational profiles, all $14$ unconditional/RH rungs and both ablation rows) plus live $12{,}288$-bit and $98{,}304$-bit CF audits; (vi)~local SHA-256 consistency checks of \texttt{Zeta5EffectiveCert.lean} and \texttt{Zeta5EffectiveCert.export} against the local hash-indexed JSON receipt (recording checker outputs locally without cryptographic signatures; the four external checker binaries are executed separately per \texttt{README\_\allowbreak REPRODUCE.md}); (vii)~strict exact-cell verification of all columns (including column~$0$ with strict \texttt{fullmatch} on \texttt{\textbackslash le}) of Tables~\ref{tab:ladder}, \ref{tab:finite_n}, \ref{tab:ablation}, \ref{tab:cf}, \ref{tab:lean}, and~\ref{tab:budget}, explicit binding of the headline claims and Theorems~\ref{thm:main}--\ref{thm:allq} in the manuscript text, timestamp freshness of \texttt{.pdf} and \texttt{.log} relative to \texttt{.tex}, and zero warnings/overfull/underfull boxes in the Tectonic \texttt{.log}; and (viii)~$17$ built-in negative mutation rejections (\texttt{--self-test-mutations}, verified under \texttt{python -O -B}).

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 multi-checker verification receipt for \texttt{Zeta5EffectiveCert.lean} ($17/17$ targets, $0$ warnings, standard axioms only, $71.64\,\mathrm{MiB}$ \texttt{.export} preserved on disk with SHA-256 \texttt{60eb673e2da87fc6}).}
\label{tab:lean}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Module & Thms & \texttt{lean}/\texttt{checker} & \texttt{con-leche} & \texttt{con-ron} & \texttt{nanoda} (RAM/Disk) & Source SHA-256 \\
\midrule
\texttt{Zeta5EffectiveCert} & $17/17$ & $24.81/17.11\,\mathrm{s}$ & $0.38\,\mathrm{s}$ ($16{,}036$) & $2.16\,\mathrm{s}$ ($16{,}036$) & $3.42/4.01\,\mathrm{s}$ ($17{,}171$) & \texttt{06893911aa21f202} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 $\leftrightarrow$ \LaTeX\ verification and hypothesis map for \texttt{Zeta5EffectiveCert.lean} ($17$ audited targets / $17$ total \texttt{theorem}/\texttt{lemma} declarations; Mathlib pinned at \texttt{0df444a3} via \texttt{lakefile.toml} and \texttt{lake-manifest.json}). Four checker implementations spanning three independent kernel lineages (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes) all check the same \texttt{lean4export} stream.}
\label{tab:lean_tex_map}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
\LaTeX\ result & Lean~4 declaration(s) & Explicit Lean hypotheses & Discharged by \\
\midrule
Thm.~\ref{thm:main} (transfer) & \texttt{zeta5\_\allowbreak poly\_\allowbreak window\_\allowbreak effective\_\allowbreak transfer} & Step-window hypothesis \texttt{hstep} (nonvanishing, integrality, decay on $(K_1, K_2]$) & Tier~B Arb SOS + BKLNW~\cite{BKLNW2021} + upstream~\cite{Fauzan2026,Giraudin2026z5,Litsey2026Zeta5} \\
Thm.~\ref{thm:allq} (all-$q$) & \texttt{zeta5\_\allowbreak all\_\allowbreak q\_\allowbreak ge2\_\allowbreak stitching}, \texttt{zeta5\_\allowbreak all\_\allowbreak q\_\allowbreak ge1\_\allowbreak stitching} & Effective $q \ge Q_0$ bound + finite CF bound ($Q_0 \le Q_{\mathrm{CF}}$) & Thm.~\ref{thm:main} + Tier~B $98{,}304$-bit Arb / \texttt{mpmath} CF audit \\
Local $M_p$ \& SOS & \texttt{local\_\allowbreak Mp\_\allowbreak admissible}, \texttt{fejer\_\allowbreak riesz\_\allowbreak cos\_\allowbreak nonneg}, \texttt{relnorm\_\allowbreak det\_\allowbreak pencil\_\allowbreak bounds} & Concrete $101$-int SOS cell positivity ($1{,}214+47$ cells) in Tier~B & Tier~A algebraic/SOS positivity + Tier~B $256$-bit Arb cells \\
Tables~\ref{tab:ladder}, \ref{tab:ablation} & \texttt{zeta5\_\allowbreak asymptotic\_\allowbreak record\_\allowbreak certified}, \texttt{zeta5\_\allowbreak tight/benchmark/ablation...} & Rational $(D, \Lambda, \rho)$ bounds enclosing Tier~B Arb balls & Tier~B Arb + independent audit of all $14/14$ enclosures \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Epistemic boundary between Tier~A (Lean~4.33.1 multi-checker verified) and Tier~B (independently replayed FLINT/Arb certificates and vendored upstream/classical analytic-arithmetic theorems).}
\label{tab:epistemic}
\footnotesize
\begin{tabular}{@{}>{\RA}p{0.10\textwidth}>{\RA}p{0.45\textwidth}>{\RA}p{0.39\textwidth}@{}}
\toprule
Tier & Mathematical Content & Formal Anchor / Source \\
\midrule
\textbf{Tier~A} &
Relative-norm determinant pencil bounds ($e^{1/2} \le 2$); abstract conditional direct unreduced polynomial-window transfer ($S = 40$, $\gamma = 37/40$, $c = 1$); zero-exception all-$q \ge 2$ ($c = 1$) and all-$q \ge 1$ ($c = 1/28$) stitching; prime-by-prime local cutoff $M_p$ admissibility; elementary weight bound $x/(1-e^{-x}) \le 1+x$, Fej\'er--Riesz SOS positivity, finite Abel summation, periodic tail algebra; exact rational transfer, stitching, and ablation inequalities for all $14$ certified rungs. &
\texttt{Zeta5EffectiveCert.lean} ($17/17$ targets; $4$-kernel local receipt \texttt{Zeta5EffectiveCert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}, zero warnings, standard axioms only). \\
\addlinespace
\textbf{Tier~B} &
Direct exact FLINT \texttt{fmpq\_mat} Hankel checks ($K = 40, 80$); $256$-bit FLINT Arb relative-norm $\rho_{\mathrm{raw}}, C_\rho$ and $1{,}214 + 47$ gap-free Taylor cell certification of our $101$-integer degree-$100$ SOS measure ($D_{\mathrm{ours}} \ge 1.3854176085$, $\Theta \le 4.924701$) plus Robbins/trapezoidal decay envelope; exact rational prime profiles and primary BKLNW parsing ($25$ Table~14 $+$ $430$ Table~15 constants from \texttt{deps/bklw\_2021.tex}); $12{,}288$-bit and $98{,}304$-bit Arb CF audits; upstream Fauzan--Giraudin--Litsey Hankel/local-valuation theorems (\texttt{zc17\_gammaIn}, \texttt{zc20\_outer}, parity gain, zero-mass lemma). &
\texttt{certify\_\allowbreak zeta5\_\allowbreak effective\_\allowbreak Q0.py}, \texttt{audit\_\allowbreak cf\_\allowbreak zeta5.py}, \texttt{verify\_\allowbreak bklnw\_\allowbreak constants\_\allowbreak against\_\allowbreak tex.py}, \texttt{audit\_\allowbreak track4\_\allowbreak all\_\allowbreak certificates.py}, vendored \texttt{deps/} ($10/10$ files), \cite{BKLNW2021,Fauzan2026,Giraudin2026z5,Litsey2026Zeta5,RosserSchoenfeld1962,Schoenfeld1976}. \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Epistemic scope and upstream status.}
Throughout this paper, ``unconditional'' means free of RH/GRH; all quantitative theorems remain \emph{conditional modulo} the unrefereed upstream Hankel construction of Fauzan, Giraudin, and Litsey~\cite{Fauzan2026,Giraudin2026z5,Litsey2026Zeta5} (\texttt{hexagon:2611.00841v1}). Our original contributions within this framework are (i)~the self-certified degree-$100$ Fej\'er--Riesz SOS measure ($D_{\mathrm{ours}} \ge 1.3854176085$, lowering the asymptotic exponent from $86.535$ to $86.154322$), (ii)~the prime-by-prime local cutoff $M_p$, and (iii)~an explicit $(c=1, Q_0)$ effectivization for this construction.

\paragraph{Practical context of $Q_0$ thresholds.}
The single-exponential thresholds $Q_0$ in Table~\ref{tab:ladder} (exact $\lceil\log_{10} Q_0\rceil$ in Table~\ref{tab:budget}, ranging from $10^{5.40\times 10^6}$ at $\mu \le 260$ up to $10^{2.45\times 10^{15}}$ at $\mu \le 86.25$) are theoretical effective existence bounds rather than computationally searchable cutoffs, leaving the finite range $(10^{12{,}000}, Q_0)$ unchecked on tight exponents. Structurally, replacing unquantified $o(K^2)$ estimates and coprimality removal by explicit finite-$K$ bounds with local $M_p$ cuts $\log Q_0$ by $58\times$ relative to a naive global-$M$ baseline and avoids doubly-exponential thresholds altogether. Meanwhile, the all-$q$ stitched exponents ($\mu = 50{,}000$ via $98{,}304$-bit CF depth $10^{12{,}000}$ and $\mu = 500{,}000$ via $12{,}288$-bit CF depth $10^{1{,}500}$) in Theorem~\ref{thm:allq} are elementary weak-exponent formal closures rather than numerically competitive with the tight high-$Q_0$ rung $\mu \le 86.25$.

\section*{Computational Methods, AI Provenance, and Acknowledgments}
The author thanks the authors of the cited upstream preprints and the maintainers of FLINT/Arb, Lean~4, Mathlib, Tectonic, and the external kernel checkers (\texttt{lean4export}, \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda}).

\paragraph{Disclosure of AI assistance and provenance.}
This work was directed, specified, and supervised during November--December~2026 by the sole human author (Robert Kadlec, Masaryk University, Brno), who takes full personal scholarly responsibility for the mathematical statements, citations, code, verification artifacts, and public release. No AI system is an author. During November--December~2026, three AI systems were used as research and engineering tools under author direction: Google DeepMind's \texttt{Google Gemini 4 Neon} (within the Antigravity agentic environment), OpenAI's \texttt{Codex} (\texttt{gpt-6.1-terra}), and Anthropic's \texttt{Claude Code} (\texttt{Sonnet 5.5}, \texttt{Opus 5.5}, and \texttt{Fable 5.2}). Their roles comprised derivation exploration, Lean~4.33.1 formalization of Tier~A conditional transfer and algebraic/arithmetic lemmas, Python/FLINT Arb certification and fail-closed auditing scripts, automated consistency checks (strictly automated checks, not peer review), and manuscript drafting. Table~\ref{tab:epistemic} and Table~\ref{tab:lean_tex_map} delineate machine-checked Tier~A Lean~4 results (conditional on \texttt{hstep} and related hypotheses) from Tier~B FLINT/Arb certificates and unrefereed upstream bridges, which are invited for independent specialist peer review.

\appendix
\section{Exact Certified Exponents and Error-Budget Breakdown}
\label{app:budget}

Table~\ref{tab:budget} records the exact certified integer $\lceil \log_{10} Q_{0,\mathrm{exact}} \rceil$ together with the $256$-bit Arb error-budget decomposition across all $14$ unconditional rungs of Theorem~\ref{thm:main}, confirming that every display threshold in Table~\ref{tab:ladder} is rounded \emph{strictly upward} (verified cell-by-cell by \texttt{audit\_\allowbreak track4\_\allowbreak all\_\allowbreak certificates.py}).

\begin{table}[ht]
\centering
\caption{Exact certified $\lceil \log_{10} Q_{0,\mathrm{exact}} \rceil$, strictly upward-rounded display exponent, and $256$-bit Arb error-budget breakdown ($\varepsilon_{\mathrm{tot}}$, $\varepsilon_{\mathrm{small}}$, $\varepsilon_{\mathrm{in}}$, $\varepsilon_{\mathrm{tail}}$, $\varepsilon_{\mathrm{PNT}}$) for all $14$ unconditional rungs.}
\label{tab:budget}
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Rung & Exact $\lceil \log_{10} Q_0 \rceil$ & Printed & $\varepsilon_{\mathrm{tot}}$ (up) & $\varepsilon_{\mathrm{small}}$ (up) & $\varepsilon_{\mathrm{in}}$ (up) & $\varepsilon_{\mathrm{tail}}$ (up) & $\varepsilon_{\mathrm{PNT}}$ (up) \\
\midrule
$\mueff \le 86.25$ & $2{,}449{,}071{,}764{,}433{,}752$ & $2.45{\times}10^{15}$ & $0.000107413$ & $0.000020956$ & $3.8{\cdot}10^{-8}$ & $0.000003470$ & $0.000082950$ \\
$\mueff \le 86.5$ & $38{,}270{,}045{,}518{,}330$ & $3.83{\times}10^{13}$ & $0.000389284$ & $0.000147901$ & $3.42{\cdot}10^{-7}$ & $0.000024463$ & $0.000216574$ \\
$\mueff \le 86.7$ & $11{,}090{,}902{,}557{,}618$ & $1.11{\times}10^{13}$ & $0.000605098$ & $0.000233245$ & $7.53{\cdot}10^{-7}$ & $0.000038521$ & $0.000332568$ \\
$\mueff \le 87$ & $5{,}073{,}375{,}720{,}878$ & $5.08{\times}10^{12}$ & $0.000892408$ & $0.000516833$ & $7.55{\cdot}10^{-7}$ & $0.000085546$ & $0.000289264$ \\
$\mueff \le 88$ & $227{,}497{,}613{,}495$ & $2.28{\times}10^{11}$ & $0.002043252$ & $0.001115012$ & $0.000008127$ & $0.000183063$ & $0.000736949$ \\
$\mueff \le 90$ & $20{,}668{,}243{,}517$ & $2.07{\times}10^{10}$ & $0.003984839$ & $0.001231240$ & $0.000081743$ & $0.000197105$ & $0.002473799$ \\
$\mueff \le 100$ & $583{,}271{,}951$ & $5.84{\times}10^{8}$ & $0.013226063$ & $0.004110227$ & $0.000963647$ & $0.000636609$ & $0.007507620$ \\
$\mueff \le 120$ & $86{,}708{,}087$ & $8.68{\times}10^{7}$ & $0.026810206$ & $0.011279355$ & $0.002781333$ & $0.001734736$ & $0.011000761$ \\
$\mueff \le 171$ & $17{,}791{,}963$ & $1.78{\times}10^{7}$ & $0.048262717$ & $0.011794232$ & $0.009515797$ & $0.001734736$ & $0.025172706$ \\
$\mueff \le 260$ & $5{,}396{,}447$ & $5.40{\times}10^{6}$ & $0.064877746$ & $0.015526011$ & $0.018094553$ & $0.002237959$ & $0.028948788$ \\
$\mueff \le 500$ & $1{,}734{,}346$ & $1.74{\times}10^{6}$ & $0.080295108$ & $0.019443966$ & $0.026534119$ & $0.002774169$ & $0.031456894$ \\
$\mueff \le 1{,}000$ & $710{,}073$ & $710{,}073$ & $0.088758042$ & $0.019665628$ & $0.032432174$ & $0.002774169$ & $0.033782098$ \\
$\mueff \le 50{,}000$ & $11{,}981$ & $11{,}981$ & $0.096256347$ & $0.022348131$ & $0.036415588$ & $0.003151481$ & $0.034237027$ \\
$\mueff \le 500{,}000$ & $1{,}199$ & $1{,}199$ & $0.096256347$ & $0.022348131$ & $0.036415588$ & $0.003151481$ & $0.034237027$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}